\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{Covering seven-sets on 96 points\texorpdfstring{\\}{ }by binary coset words}{\ResearchAdrian}{Coset-word coverings on 96 points}{Combinatorics}{Preprint}
\hypersetup{pdfkeywords={Covering designs, binary affine spaces, coset words, blocking sets, ORCID 0009-0002-2789-4772}}
\renewcommand{\ResearchAuthor}{\ResearchAdrian\\[-1pt]{\small\href{https://orcid.org/0009-0002-2789-4772}{ORCID 0009-0002-2789-4772}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F_2}
\newcommand{\D}{\mathcal D}
\newcommand{\im}{\operatorname{im}}
\pdftrailerid{}
\begin{document}
\ResearchOpening
\begin{abstract}
Morello covered every seven-set on three copies of $\F^5$ with 332 blocks of size 48. We prove that 332 is the minimum in his coset-word model without requiring shared labels, even if blocks meeting only two groups may be chosen individually. We classify all minimisers for the fixed groups. Up to linear changes of coordinates, each consists of 248 diagonal blocks and 84 blocks determined by six freely chosen three-spaces of normals. Allowing incomplete words on three groups gives an example of the same size outside this classification, even up to arbitrary relabelling. The unrestricted covering number $C(96,48,7)$ is not determined here.
\end{abstract}

\section{The covering problem}

Can one save a block in Morello's construction of 332 blocks for $C(96,48,7)$ by dropping the shared labels? This is the case $(m,j)=(5,3)$ of \cite[\S7, question 2]{I}. Here $C(v,k,t)$ is the least number of $k$-subsets of a $v$-set needed to contain every $t$-subset. We show that no saving is possible for these parameters in the coset-word model. We call each seven-set a target.

The points form three fixed groups, each a copy of $V=\F^5$. Write $U^*=U\setminus\{0\}$ for $U\le V$ and $P=V^*$. We identify normals with vectors by the dot product. A \emph{word} specifies a linear subspace in each group it uses. Its blocks are unions of one coset of each chosen subspace, with all independent coset choices included. A half has equation $x\cdot p=e$ with $x\in P$ and $e\in\F$. A quarter has two independent equations. We call its two-dimensional space of normals a \emph{line}, using vector dimensions throughout.

The nonempty parts have sizes that are powers of two summing to 48. This gives the three forms of \cite[Lemma 3]{I}, up to permutation. We relax the rule for form III.
\begin{center}
\begin{tabular}{cllr}
\toprule
Form & Group sizes & Choice of directions & Blocks per choice\\
\midrule
I   & $16,16,16$ & Three half normals & 8\\
II  & $32,8,8$   & Two lines & 16\\
III & $32,16,0$  & One half normal & 1 or 2\\
\bottomrule
\end{tabular}
\end{center}
In form III either offset may be selected separately. In forms I and II we require the full word. Discard repetitions. The group sizes and the differences within each part recover a block's form and directions, so these counts add.

\begin{theorem}\label{main}
Every covering of the seven-sets by blocks as above has at least $332$ blocks. Equality holds precisely for the following families, up to independent invertible linear changes of coordinates in the three groups.
\begin{enumerate}
\item Take the $31$ words of form \textup{I} with normal triples $(x,x,x)$ for $x\in P$.
\item For each ordered pair of distinct groups $(i,j)$ choose a three-space $S_{ij}\le V$ independently. Take group $j$ whole together with a half of group $i$ for every normal in $S_{ij}^*$ and both offsets.
\end{enumerate}
In particular, no word of form \textup{II} occurs at equality.
\end{theorem}

\paragraph{Normal spaces and the construction.}
If a target has $s_i>0$ points in group $i$, let $N_i$ be the orthogonal complement of the span of their differences. Then $\dim N_i\ge6-s_i$. A coset contains these points exactly when its normals lie in $N_i$ and it contains one specified point, the \emph{anchor}. Realise any $d$-space $N_i$ by an arbitrary anchor and its translates by a basis of $N_i^\perp$ \cite[Lemma 4]{I}. This costs $6-d$ points. Thus at fixed anchors we can test all normal spaces with dimensions summing to 11 on three occupied groups or to five on two. An empty group imposes no condition.

Morello's construction \cite[Theorem~1 and \S3]{I} already allows the six spaces to be chosen independently, two for each omitted group. Write $\D$ for the 248 diagonal blocks in part 1 of Theorem~\ref{main}. For three occupied groups the sum of the normal dimensions is at least 11, so $\dim(N_1\cap N_2\cap N_3)\ge11-2\cdot5=1$. On two groups the sum is at least five. One normal space, say $N_i$, has dimension at least three, so it meets $S_{ij}$ off zero. A single occupied group can be taken whole. This gives $31\cdot8+6\cdot7\cdot2=332$ blocks.

\paragraph{Where the label restriction enters.}
In Morello's shared-label model \cite[Definition 5]{I} at $(m,j)=(5,3)$, the normals of each triple agree in their first four coordinates after fixed changes of basis. Form II is impossible, since each line would have to lie in a one-dimensional kernel. Form III comes in full words. Castro Puertas \cite[Theorem 1]{BC} proves the minimum of 332 under these conditions. His proof projects triples onto two groups and finds a perfect matching within the label classes, which have at most two vertices on each side and no isolated vertices. His pair bound \cite[Lemma 2]{BC} allows an arbitrary bijection.

Without labels, positive degrees alone do not imply a matching. For instance, take edges $(1,1),(2,1),(3,2),(3,3)$ and $(i,i)$ for $4\le i\le31$. The first two left vertices have just one neighbour between them. The example uses only the degree condition. We will allow collisions in the retained map and account separately for any missing normals due to form II.

Morello \cite[Theorems 6 and 14]{I} proves total optimality with labels for $j\le2$ and treats the case without labels on 24 points. His completion estimates \cite[Theorems 3 and 5]{II} start with $\D$ fixed. The earlier theorem of Castro Puertas \cite[Theorem 1]{CP} has strength 11 at $m=5$. Valiyaparampil \cite{V} changes the starting hyperplanes. At three groups his Theorem~1 requires $m\ge6$ and his Theorem~2 requires an integer $1\le r\le t/64$. Here $m=5$ and $t=7$.

\section{A pair bound without a matching}

Call a space \emph{free} of $X\subseteq P$ if it misses $X$. An $X$-free $i$-space $L$ extends to a free $(i+1)$-space whenever $(|X|+1)2^i<32$. Choose a vector outside $L$ and all $x+L$ with $x\in X$. Thus $X$ has at least seven points if it meets every three-space, and at least 15 if it meets every line.

We give elementary proofs of the two blocking facts we use. By the Bose--Burton theorem \cite[Theorem 1.1]{GS}, seven points of $P$ meeting every three-space form the nonzero part of a three-space. Otherwise two of them sum to a point outside the set. Extend its span to a free line. The seven points occupy at most six of the seven nonzero cosets of this line since the two chosen points have the same image. A missed coset extends the line to a free three-space.

If $C\subseteq P$ meets every line and $|C|\le18$, then $C$ contains $H^*$ for a hyperplane $H$. Govaerts and Storme \cite[Theorem 1.4(3)]{GS} give this up to size 20. Here $S=P\setminus C$ has size at least 13 and contains no line. Seek a linear form taking value one on $S$. If the equations are inconsistent, adding some of them gives $0=1$, so an odd subset of $S$ sums to zero. A smallest such subset has no proper dependence, since either that dependence or its complement would be shorter and odd. Its size is at most six by rank, and one and three are excluded.

The successive partial sums of its five elements, starting and ending at zero, form a five-cycle with differences in $S$. Consecutive vertices of any translate cannot both belong to $S$, since their sum is in $S$. Thus each translate meets $S$ in at most two vertices. Each cycle vertex visits $S$ exactly $|S|$ times over the 32 translations, giving $5|S|\le64$, a contradiction. The kernel of the required form gives $H$.

\begin{lemma}\label{graph}
Let a bipartite multigraph on two copies of $P$ have no isolated vertices and $31+s$ edges, counting multiplicities. Mark $p$ vertices in total. For every $U,W\le V$ with $\dim U+\dim W=5$, suppose that $U^*$ or $W^*$ contains a mark on its own side or that an edge joins $U^*$ to $W^*$. Then
\[
                         p+s\ge14.
\]
Equality holds precisely when the edges form a perfect matching and the marks on each side are the nonzero part of a three-space.
\end{lemma}

\begin{proof}
Suppose $p+s\le14$. Put the smaller marked set $X$ on the left and write $x=|X|$. Retain one edge at each left vertex to obtain a function $g:P\to P$. Add the right endpoints of all discarded edges to the right marks, giving a set $Y$ of size $y$. Then
\[
 y\le14-x,\qquad s\le14-2x,\qquad |\im g|\ge31-s.
\]
The last inequality holds because a lost right vertex needs at least one discarded edge. For every $X$-free $U$, the set $C_U=Y\cup g(U^*)$ meets every $(5-\dim U)$-space. Indeed any discarded edge that witnessed the test has its right endpoint in $Y$. If $x\le2$, take a free hyperplane $U$. Then $|C_U|\le14+15<31$, impossible.

Suppose $3\le x\le6$. For each free three-space $U$, the set $C_U$ meets every line and has at most $11+7=18$ points. Choose a hyperplane $H_U$ with $H_U^*\subseteq C_U$. We show that this hyperplane is the same for all such $U$. If $U$ and $U'$ share a line, then $|U^*\cup (U')^*|\le11$ and hence $|C_U\cup C_{U'}|\le y+11\le22$. Two distinct hyperplanes have 23 nonzero points in their union.

Otherwise the intersection $L=U\cap U'$ has dimension one. In $V/L$ the two images are complementary two-spaces. Choose one nonzero vector from each image. The inverse image of their span is a three-space sharing a line with each of $U,U'$. There are nine choices. Each point outside $U\cup U'$ lies in just one of these spaces, since its image has two uniquely determined nonzero components. Since $U,U'$ are free, the $x$ marks exclude at most $x\le6$ choices. A free intermediate space proves $H_U=H_{U'}$ in this case too.

Free three-spaces exist by extension. Write $H$ for their common hyperplane. Each $b\in H^*\setminus Y$ occurs in $g(U^*)$ for every free three-space $U$. The preimage may depend on $U$. Still, $X\cup g^{-1}(b)$ meets every three-space, so $|g^{-1}(b)|\ge7-x$. There are at least $15-y\ge x+1$ such $b$. Counting preimages beyond the first per nonempty fibre gives
\[
           (x+1)(6-x)\le31-|\im g|\le s\le14-2x .
\]
This excludes $x=3,4,5$. For $x=6$, the inclusion $H^*\setminus Y\subseteq g(U^*)$ and $y\le8$ force the same seven images for every free three-space $U$. Every point outside $X$ extends to such a space. Hence $|\im g|\le7+6$, contradicting $|\im g|\ge31-s$.

We have $x=7$, so $s=0$ and each side has seven marks. Positive degrees force a perfect matching. A free three-space on either side would leave at most $7+7=14$ points to meet all lines on the other. The first blocking observation gives the asserted form of both sets. Conversely these marks suffice for every matching since at least one test space has dimension at least three.
\end{proof}

\section{Words with quarters}

Consider a covering with at most 332 blocks. Write $h$ for the number of words of form I, called triples. Let $r_i$ count words of form II whole in group $i$, and put $\ell=r_1+r_2+r_3$. For fixed anchors in groups $i,j$, call a block of form III on this pair \emph{active} if it contains both anchors. Write $f_{ij}$ for the number of active blocks, counting both orientations. A block on this pair is active with probability $1/2$ for independent uniform anchors. Thus the number of blocks of form III on the pair is $2\mathbb E f_{ij}$. Halving the total block count gives
\begin{equation}\label{cost}
 4h+8\ell+\sum_{i<j}\mathbb E f_{ij}\le166,\qquad h+2\ell\le41 .
\end{equation}

Say that group $i$ has \emph{full support} if every $x\in P$ occurs in position $i$ of a triple. For two groups with full support, project the $h$ triples on them, counting multiplicities. At fixed anchors mark each active half normal on its own side. For each word of form II choose one quarter on the pair and mark any one of its nonzero normals. Such a quarter always exists. If the word covers a target on this pair, that mark lies in the corresponding normal space. A covering triple gives a projected edge, and a covering block of form III must be active. Thus all two-group tests satisfy Lemma~\ref{graph}, with at most $f_{ij}+\ell$ marks. Writing $s=h-31$, we obtain
\begin{equation}\label{pair}
             f_{ij}\ge14-s-\ell \qquad\text{for two groups with full support.}
\end{equation}

We now bound the cost of missing directions. The three indices $i,j,k$ below are distinct. There are 155 lines and 155 three-spaces in $V$. A point of $P$ lies on 15 lines and in 35 three-spaces. A line lies in seven three-spaces. These counts follow by counting ordered bases in $V$ or in the quotient by the prescribed subspace.

\paragraph{Full support when $\boldsymbol{r_i\le1}$.}
If $r_i=0$, tests of dimensions $(1,5,5)$ in positions $i,j,k$ force full support at $i$, since no quarter in that position can fit. Thus $h\ge31$ and $\ell\le5$ by \eqref{cost}.

If $r_i=1$, use dimensions $(2,4,5)$. For the line in position $i$ exclude the at most $\ell-1$ lines of quarters from words whole elsewhere. Each remaining line must contain the $i$-normals of at least three triples, counted with multiplicity. Otherwise we can choose a hyperplane in position $j$ avoiding their at most two partner points and failing to contain the $j$-line of the one word whole in $i$. Indeed, extend two distinct points to a basis. Forms taking value one on both have arbitrary values on the rest of the basis, so their common kernel is the span of the sum of the two points. For one point the common kernel is zero. Thus some such form is nonzero on the prescribed line, which is immediate also with no partner points. Its kernel would give an uncovered test. Summing over the lines,
\[
                 15h\ge3(156-\ell).
\]
Together with \eqref{cost} this gives $\ell\le5$ and $h\ge31$ by integrality. If a normal were missing, the 15 lines through it would partition the other 30 points into pairs. At least $16-\ell$ of those lines remain, whence $h\ge3(16-\ell)>41-2\ell$. This proves full support whenever $r_i\le1$.

\paragraph{A test on three-spaces.}
Suppose every three-space meets $X\subseteq P$ or contains one of $r$ given lines. For $0\le r\le6$ we will use the following lower bounds $z(r)$ on $|X|$.
\[
\begin{array}{c|rrrrrrr}
 r &0&1&2&3&4&5&6\\ \hline
 z(r)&7&7&7&6&5&5&5
\end{array}
\]
It suffices to count free three-spaces for $a=4,5,6$ forbidden points. Enlarging a smaller forbidden set in $P$ cannot increase the number of free three-spaces. For each point outside the forbidden set project modulo its span to dimension four. Enlarge the projected forbidden set to $a$ nonzero points if necessary. Of the 35 lines in the quotient, the number missing this set is at least
\[
  35-7a+\binom{a}{2}-
  \left\lfloor \frac{a\lfloor(a-1)/2\rfloor}{3}\right\rfloor .
\]
Indeed each point is on seven lines, a pair determines one line and at most $\lfloor(a-1)/2\rfloor$ lines through each point lie entirely in the set. Inclusion and exclusion give the bound. The three values are $12,7,4$. A missed line lifts to a free three-space through the chosen point. Multiplying by $31-a$, dividing by seven and rounding up gives at least $47,26,15$ free three-spaces, respectively. Each given line accounts for at most seven of these. Since $47>6\cdot7$, $26>3\cdot7$ and $15>2\cdot7$, the bounds follow.

Use tests of dimensions $(3,3,5)$. Exclude the at most $7r_j$ three-spaces $U$ in position $i$ containing an $i$-line from a word whole in $j$. For each remaining $U$, take the $j$-partners of triples with $i$-normal in $U$. For each word whole in $k$ whose $i$-line lies in $U$, add one point of its $j$-line. These points must meet every three-space in $j$ except those containing a $j$-line from a word whole in $i$. Hence we need at least $z(r_i)$ points for this $U$. Each triple can contribute for at most 35 choices of $U$, each word whole in $k$ for at most seven. Thus
\begin{equation}\label{three}
         35h\ge(155-7r_j)z(r_i)-7r_k\qquad (r_i\le6).
\end{equation}

If all $r_i\ge2$, order them as $a\le b\le c$ and use \eqref{three} in this order. We have $a\le6$ by \eqref{cost}. Substituting $h\le41-2(a+b+c)$ gives
\[
\begin{array}{ccl}
 a=2 &\Longrightarrow& b+3c\le10,\\
 a=3 &\Longrightarrow& 28b+63c\le295,\\
 a\ge4 &\Longrightarrow& 70a+35b+63c\le660 .
\end{array}
\]
The last line is impossible. The first two leave only $(2,2,2)$ with $h\ge28$ or $(3,3,3)$ with $h\ge23$, respectively. Including the earlier case $\ell\le5$, we now have $r_j\le5$ and $r_i+r_k\le7$ in every order.

\paragraph{At least four blocks at each pair of anchors.}
Every 14-point subset of $P$ misses at least eight lines. Its complement $S$ has 17 points. For $x\in S$, the sets $S$ and $x+S$ intersect, giving a line in $S$. The remaining 14 points of $S$ are distributed among the seven nonzero cosets of this line. They give at least seven pairs within cosets. Each such pair determines another line in $S$ since its sum lies on the first line. These lines are distinct, each having exactly two points outside the first.

Suppose $f_{ij}\le3$. Orient the pair so that the numbers of active half normals of form III in $i,j$ are $u\le1$ and $v\le3-u$, respectively. Use dimensions $(3,2)$ on this pair with these anchors. At least $155-35u-7r_j$ three-spaces in $i$ avoid the $u$ points and contain no $i$-line from a word whole in $j$. For each such space, the $v$ points and the triple partners in $j$ must meet every line except possibly $r_i+r_k\le7$, since a quarter fitting a line must have that very line of normals. Hence at least $15-v$ triples contribute. Summing gives
\[
  35h\ge (155-35u-7r_j)(15-v)\ge13(120-7r_j)>35(41-2r_j).
\]
For the middle inequality the smaller bound comes from $(u,v)=(1,2)$. The last difference is $125-21r_j>0$. This contradicts \eqref{cost}, so $f_{ij}\ge4$ at every pair of anchors.

\section{The minimum and equality}

By \eqref{cost}, the last bound gives $h+2\ell\le38$. This excludes both $(2,2,2)$ and $(3,3,3)$, so $h\ge31$ and $\ell\le3$. If $\ell=3$, at least two groups have full support. Apply \eqref{pair} to them and the bound of four to each other pair. The three means sum to at least $19-s$, while \eqref{cost} allows only $18-4s$.

For $\ell\le2$ the only possible lack of support is at a group $i$ with $r_i=2$ and $r_j=r_k=0$. If $x$ is missing there, restrict the $(3,3,5)$ tests to the 35 three-spaces through $x$ in position $i$. Each requires at least $z(2)=7$ partners. Every triple occurs in just seven such spaces, since its $i$-normal differs from $x$. This gives $7h\ge35\cdot7$, contradicting $h+2\ell\le38$.

All three groups now have full support. Combining \eqref{pair} on all pairs with \eqref{cost} yields
\[
          166\ge4(31+s)+8\ell+3(14-s-\ell)=166+s+5\ell .
\]
Consequently $h=31$, $\ell=0$ and all three means are 14. Since \eqref{pair} holds at every anchor pair, each $f_{ij}$ is identically 14. The covering has exactly 332 blocks.

\paragraph{The triples.}
Each projection of the 31 triples onto two groups is a bijection $g$ on $P$. Lemma~\ref{graph} alone allows any such bijection. The $(2,4,5)$ tests now imply that the three nonzero points of a line map to three points meeting every hyperplane. If independent, the images would admit a linear form taking value one on all three. Hence they sum to zero. Thus $g(x+y)=g(x)+g(y)$ for distinct $x,y\in P$. Extending by $g(0)=0$ gives an invertible linear map. Use the two maps from the first group to align its normals with those in the other groups. This is possible since a point map $p\mapsto Ap$ acts on normals by the inverse transpose of $A$.

\paragraph{The six completions.}
For each ordered pair $(i,j)$, consider the blocks with group $j$ whole and a half in $i$. At each anchor in $i$ at most one offset per normal is active. Thus the 14 active blocks on the unordered pair give 14 distinct marked vertices, counting the two sides separately. Lemma~\ref{graph} at equality says that the active half normals in $i$ form the nonzero part of a three-space at every anchor.

Fix $w\in P$. Sum the constant count of seven active normals over the 16 anchors in each of the two halves defined by $w$. A block with a different normal contributes eight to both sums, by independence of the two equations. The two offsets at $w$ contribute 16 to opposite sums if present. They must occur together or both be absent. Thus the active normal set is independent of the anchor and has the asserted form $S_{ij}^*$. This completes the proof of Theorem~\ref{main}.

It follows that every minimiser admits shared labels. The six subspaces describe the available choices after fixing the diagonal family. Different choices may give isomorphic coverings.

\newpage
\section{Why completeness matters for equality}

If individual affine parts are allowed in all three forms, a covering with 332 blocks can have quarters in the fixed groups. We use the pair replacement of \cite[Remark 13]{I} after changing the partition.

Name the original groups $A,B,C$ and write $B(d,e)$ for the half of $B$ of normal $d$ and offset $e$, and similarly for $C$. Fix $d\in P$ and put
\[
 B'=B(d,0)\cup C(d,1),\qquad C'=B(d,1)\cup C(d,0).
\]
The old vector coordinates are bijective on each new group. Use $\D$ on $A,B',C'$ and the pair blocks of Theorem~\ref{main} on $A,B'$ and $A,C'$. For the halves in $B'$ and $C'$ use a three-space containing $d$. For the last pair use the ordinary pair blocks on $B,C$ in the original coordinates. These cover every seven-set in $B'\cup C'=B\cup C$. The remaining targets are covered as before. The last 28 blocks miss $A$, so all $248+56+28$ blocks are distinct.

Consider a diagonal block of normal $x$ and offsets $e,f$ on $B',C'$. For a point $p$ of $B$ its equation is $x\cdot p=e+(e+f)(d\cdot p)$, and for $C$ the initial $e$ is replaced by $f$. Thus the common normal in $B,C$ is $x+(e+f)d$. If this vanishes then $e\ne f$, so one group is whole and the other empty. The diagonal blocks therefore have form I or III in the original groups.

Taking $B'$ or $C'$ whole with a half of $A$ gives form I. When $A$ is whole, a half in $B'$ or $C'$ of normal $d$ gives form III. Each of the six other normals is independent of $d$, splitting that half into two quarters in the old groups. Exactly $2\cdot6\cdot2=24$ blocks have form II. Since 24 is not a multiple of 16, they cannot be a union of complete words.

Form I is incomplete too. For $x\in P\setminus\{d\}$, the diagonal blocks give the original triple $(x,x,x)$ exactly when $e=f$, hence only four of its eight blocks. No pair block supplies the others, since the pair blocks of form I have normal $d$ in both $B$ and $C$.

\paragraph{Distinguishing the example under arbitrary relabellings.}
The number of blocks containing a pair of points is preserved by any relabelling. In Theorem~\ref{main}, two points in different groups occur together in $31\cdot2+7+7=76$ blocks. For each normal the third offset is free, and each orientation on the pair of groups contributes seven blocks. For two distinct points in one group, their difference is orthogonal to 15 nonzero normals. This gives $15\cdot4=60$ diagonal blocks. Another 28 take the group whole. Each of the two three-spaces used for halves in that group contributes three or seven blocks, according as the difference defines a nonzero or zero functional on it. The possible totals within a group are therefore 94, 98 and 102.

For a concrete mixed example take the standard basis $e_1,\ldots,e_5$ and put $d=e_5$. In the pair blocks use $\langle e_1,e_2,e_5\rangle$ for halves of $B',C'$ and $\langle e_1,e_2,e_3\rangle$ for all other halves. The points $0,e_5$ of $B$ lie in different groups $B',C'$. Thus they occur together in 62 diagonal blocks on the new groups and in none of the pair blocks involving $A$. Of the replacement blocks on $B,C$, the 14 taking $B$ whole and seven taking $C$ whole contain both points, since all seven chosen normals for $B$ annihilate $e_5$. Their multiplicity is $62+14+7=83$. No permutation of the 96 points can therefore turn this covering into a family of Theorem~\ref{main}.

Both forms I and II have been relaxed here. This leaves undecided the effect of relaxing either form alone. The example gives no lower bound for individual affine blocks or for unrestricted $C(96,48,7)$.

\newpage
\section{Checks on the examples}

The proof does not rely on a computer. The accompanying program generates two lists of blocks, one from Theorem~\ref{main} and one from Section~5. Read $e_i$ as bit $2^{i-1}$ and add $1,33,65$ to the integer value of a vector in $A,B,C$, respectively. The pair of multiplicity 83 above has labels 33 and 49.

With Python 3.9 or later, \texttt{python3 -I -B anc/verify.py} checks finite steps and generates the lists. Its 42 deletion tests in normal spaces remove whole words from a sample completion. Adding \texttt{-{}-full} uses a C++17 compiler to test all $11{,}919{,}192{,}480$ seven-sets for each list. As a negative control this full test removes just one block from the mixed list, row 29 in lexicographic order. This is the unique block covering $\{1,2,3,5,9,33,49\}$. The program detects the gap.

A separate check, \texttt{python3 -I -B anc/witnesses.py}, counts all pairs in each list and verifies a seven-set unique to each block. These 664 witnesses show that neither list admits a single deletion. They give no lower bound for other coverings.

\paragraph{Contributions and use of AI.}
Adrián Castro Puertas directed the investigation. \mbox{OpenAI Codex} searched the literature, developed and checked the arguments, wrote and ran the code and drafted the manuscript. A separate ChatGPT Pro reviewer suggested the pair count in Section~5 and reported the effect of deleting each block. Codex rechecked the argument and generated and verified the witnesses. The same AI reviewer then examined the revised proof and reported checking both coverings and all 664 witnesses. There has been no independent human peer review.

\end{document}